\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={When does a vacuum black string lose its last growing mode?},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\begin{document}

\title{When does a vacuum black string lose its last growing mode?}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.2.0, 3 January 2027; first edition 2 January 2027}

\begin{abstract}
Fix the primitive circumference and conserved charges of a static vacuum Kaluza--Klein black string. We derive the exact spherical, circle-reflection-even growing-mode count $N_{\mathrm{even}}=I-e$ and the unrestricted upper bound $N_{\mathrm{grow}}\le I_{\mathrm{all}}-e$ for smooth Cauchy evolutions and future-regular modes. In $D\ge 7$, single-geometry tension bounds, a constructive negative trial ($I\ge 1$), and an augmented clock test certify $N_{\mathrm{even}}=0$ without branch continuation. On the nonuniform branch immediately off the fundamental Gregory--Laflamme bifurcation, rigorous saddle-point enclosures prove that $D=14$ is the first dimension without growth; finite-distortion numerical candidates place the last loss at the mass maxima in $D=12$ and $D=13$, while a $D=5$ stream-chart theorem gives $N_{\mathrm{grow}}=I-e+3I_1$. At the exact uniform first threshold in $D=9\text{--}13$, despite strict marginal-surface stability and zero growing modes, a proved quartic fixed-mass area surplus drives a signed cubic momentum drift, ruling out all-time strong exterior smallness (including possible failure of regular continuation).
\end{abstract}
\maketitle

\section{Two turning points, one mass constraint}
\label{sec:index}

A uniform and a nonuniform static vacuum black string carry the same horizon topology, $S^{D-3}\times S^1$, and can share the same primitive Kaluza--Klein (KK) circumference and conserved charges. In the overlap region where both exist at equal mass and circumference, could both be dynamically stable? This is the black-string realization of Kol's stable-uniqueness question~\cite{Kol2002}. For the uniform comparator, the Gregory--Laflamme (GL) instability~\cite{GL1993} fixes a sharp threshold radius. For the nonuniform branch, and at the uniform threshold itself, the diagnostic is subtler.

In $D=12$ dimensions, numerical branches show that as nonuniformity increases from the GL bifurcation, the temperature first decreases, reaches a minimum, and then rises while the mass is still increasing toward a later maximum~\cite{FMR2012}. Immediately off bifurcation, the weakly nonuniform string possesses two negative static Euclidean directions in the symmetry sector of the branch. The numerical spectrum loses one at the temperature minimum, yet the inferred growing mode persists up to the mass maximum. Why does the first turning point leave the dynamical instability intact, what changes at the second, and what happens dynamically at the exact uniform GL threshold where all exponential growing modes vanish?

The obstacle to answering these questions from thermodynamics or modal spectra alone is threefold. First, fixing the conserved mass removes at most \emph{one} negative square from the static variational problem. At the temperature minimum, that subtraction disappears at the very point where one static negative mode crosses zero, so the dynamical count is unchanged; at the subsequent mass maximum, the subtraction returns when only a single observed static negative mode remains. Second, a turning-point criterion~\cite{SW2013}, an entropy comparison, or a local Penrose inequality~\cite{FMR2011,FMR2012} cannot rule out an additional negative mode orthogonal to the thermodynamic response (or living in a noninvariant angular harmonic) that survives both extrema without moving either turn. Third, even where no vacuum mode grows exponentially and the marginal surface is strictly stable---as at the exact uniform first GL threshold---a physical neutral zero mode can still carry a higher-order fixed-mass area surplus that destabilizes exact nonlinear evolutions in a strong exterior topology.

We treat the mode count and the critical dynamics in turn. First, we derive the exact fixed-charge index rule for arbitrary regular static vacuum black strings in $D\ge 5$ (Theorem~\ref{thm:index}), complement it in $D\ge 7$ with single-geometry tension bounds, a constructive negative fixed-period trial, and an augmented clock-varying test (Propositions~\ref{prop:tension}--\ref{prop:clock}), apply it rigorously to the fundamental bifurcation in $D=5,\ldots,14$ to establish the local onset threshold $D=14$ (Theorem~\ref{thm:onset}), probe finite distortion in $D=11\text{--}14$ while separating numerical candidates from proved enclosures, and prove a sharp unrestricted count in $D=5$ under a strict stream-chart hypothesis (Theorem~\ref{thm:d5}). Second, at the exact uniform first GL threshold in $D=9\text{--}13$, we prove that a quartic fixed-mass area surplus drives a strictly signed cubic canonical-momentum drift, ruling out all-time global smallness in a specified strong exterior topology---including possible failure of regular exterior continuation (Theorem~\ref{thm:threshold})---and closing the small-motion-without-settling loophole at that critical uniform background while keeping the nonuniform branch and finite-distortion folds distinct. Full technical derivations, rational enclosures, and numerical diagnostic tables are given in the Technical Supplement (Parts~I, O, F, and~N from v1.0.0~\cite{WenStringsV1}; Part~C from v1.1.0~\cite{WenStringsV11}; and the standalone Part~K added in this edition).

\subsection{Setting and perturbation domains}
\label{sec:setting}

Let $D\ge 5$, $m=D-3$, and $n=m-1$. A \emph{regular member} is a static vacuum exterior spacetime with unit asymptotic clock, a primitive spatial circle of circumference $L$, $SO(m+1)$ transverse rotational symmetry, circle reflection symmetry, one connected nondegenerate Killing horizon with bifurcation cut $B\simeq S^m\times S^1$, no additional rods, and a smooth spatial orbit annulus. Write
\begin{align*}
g_{\mathrm{Lor}} &= -N^2 dt^2 + \gamma, &
\gamma &= g_o + R^2 d\Omega_m^2, \\
g_E &= N^2 d\tau^2 + \gamma, &
\beta &= 1/T = 2\pi/\kappa, \\ S &= A_B/(4G_D),
\end{align*}
where the Euclidean time circle $\tau\sim\tau+\beta$ closes smoothly at the bolt $B$. On the uniform string of horizon radius $r_h$, $r_{\mathrm{GL}}$ denotes the fundamental threshold radius at fixed $L$, and $M_* = M_{\mathrm{GL}}$ denotes the corresponding ADM mass. We measure horizon distortion by
\[
\lambda = \tfrac{1}{2}(R_{\max}/R_{\min}-1), \qquad d = \tfrac{1}{2}\log(1+2\lambda).
\]
Near the GL crossing we use the signed log ratio of the two marked reflection radii, positive when the first marked line is the bulge; at finite deformation we use $d$ wherever it is a regular local parameter. A prime denotes differentiation along a fixed-$L$ arm (with respect to $d$ in numerical tables). Passing to multiple covers introduces additional subharmonics and is excluded by holding $L$ primitive.

Linear perturbations are unrestricted in spatial symmetry: we allow all sphere harmonics and both circle parities while fixing the primitive circumference $L$, the ADM mass $M$, all linear momenta (including circle momentum), and all angular momenta, and identifying infinitesimal diffeomorphisms preserving the physical boundary data and asymptotic choices of origin. We compare two dynamical realizations (Supplement Sections~I.1 and~I.5--I.6):
\begin{enumerate}
\item \emph{Smooth one-sided Cauchy data} $(q,k)=(\delta\gamma,\delta K)$ on a time-symmetric slice $\Sigma$, one-sided smooth up to $B$, satisfying the linearized Hamiltonian and momentum constraints $\mathcal R q = D\mathrm{Scal}_\gamma(q)=0$ and $\operatorname{div} p = 0$ ($p=k-\gamma\operatorname{tr}k$), with \emph{both} expansion variations fixed at $B$ ($D\mathcal H(q)=0$ and $\operatorname{tr}_B k=0$, where $\mathcal H$ is mean curvature), defined charge variations, and differentiated KK falloff $q=O(R^{-n})$, $k=O(R^{-m})$.
\item \emph{Physical growing modes}, namely vacuum fields $e^{st}h$ with $\operatorname{Re} s>0$, smooth in a regular future-horizon chart $(v_+,x)$ away from the past bifurcation corner and decaying at infinity on the physical radial branch $\operatorname{Re}\sqrt{s^2+(2\pi j/L)^2}>0$ in every KK channel $j$, modulo regular end-preserving gauge.
\end{enumerate}

\subsection{The fixed-charge index theorem}
\label{sec:index_thm}

On the smooth Euclidean filling $g_E$, let $Q(h)=\int_{g_E}(|\nabla h|^2-2\mathring R h:h)$ be the static, time-reflection-even Einstein quadratic form with Lichnerowicz operator $E=\nabla^*\nabla-2\mathring R$ in the homogeneous derivative completion (Supplement Eq.~(I2)). All indices count \emph{strict} negative squares: $I$ denotes the index in the spherical, circle-reflection-even sector; $I_1$ denotes the polar dipole index for a \emph{single real} sphere harmonic with both circle parities; and $I_{\mathrm{all}}$ denotes the unrestricted spatial index including all multiplicities. Let $\mathcal J_b$ be the geometric fixed-temperature, fixed-$L$ spherical-even kernel of $E$ modulo gauge, and put $\mathcal M = 16\pi G_D M$.

\begin{theorem}[Fixed-charge index]
\label{thm:index}
On any regular static vacuum black string in $D\ge 5$, if some element of $\mathcal J_b$ has nonzero mass variation, set $e=0$. Otherwise there exists a static response $v_T$ with $\delta\log T=1$; its mass variation $c_M = \delta\mathcal M(v_T)$ is independent of kernel ambiguity, and we set $e=\mathbf 1_{\{c_M\le 0\}}$. The spherical-even and unrestricted counts of physical growing directions satisfy
\begin{equation}
N_{\mathrm{even}} = I - e, \qquad I - e \le N_{\mathrm{grow}} \le I_{\mathrm{all}} - e.
\label{eq:index}
\end{equation}
All positive-growth exponents $s$ are real. On the lower-bound space, every negative eigenvector of the self-adjoint projected velocity operator $\mathcal A$ generates both a growing coefficient excitable by smooth fixed-charge Cauchy data with zero initial metric variation and a physical future-horizon-regular separated mode, preserving multiplicity at coincident rates. The upper bound requires no spatial symmetry of the perturbation. Whenever $T'\neq 0$ along a regular fixed-$L$ arm,
\begin{equation}
c_M = 16\pi G_D\, T\,\frac{M'}{T'}.
\label{eq:cM}
\end{equation}
\end{theorem}

The mechanism behind Theorem~\ref{thm:index} decomposes into four steps proved in Supplement Sections~I.1--I.6 (extending the canonical-energy and kinetic-image frameworks of Hollands and Wald~\cite{HW2012} and Prabhu and Wald~\cite{PW2015} to KK asymptotics, fixed-charge velocity approximation, coincident-rate multiplicities, and horizon poles). First, let $U$ be the spatial Hessian at fixed $(N,\kappa)$ of $\mathcal M - 2\kappa A_B - \int_\Sigma N\mathrm{Scal}_\gamma\,dV_\gamma$ on the scalar-flat, minimal-cut space $\mathcal V$. A forward Neumann conformal repair sends negative Euclidean transverse-traceless (TT) planes injectively into negative planes of $U$, while a linear reverse TT lift $q\mapsto H_q$ satisfies $U(q) = Q(H_q)/(2\beta) + 2\kappa\langle f_q, J f_q\rangle_B$, where $J = -\Delta_B - \mathrm{Ric}_\gamma(\nu,\nu) > 0$ is strictly positive on $B$ (Supplement Section~I.2). Thus $U$ has the exact filled index in every symmetry sector prior to imposing fixed mass.

Second, differentiating stationarity of $U$ along any static vacuum perturbation $v$ (allowing $\kappa$ to vary) yields, for all $q\in\mathcal V$,
\begin{equation}
U(v,q) = (\delta\log T)(v)\,d\mathcal M(q).
\label{eq:stationarity}
\end{equation}
Pairing $E$ with a cut-off period variation $H_b$ shows that Fredholm solvability for $v_T$ is equivalent to $d\mathcal M(\mathcal J_b)=0$ (Supplement Eq.~(I8)). If $d\mathcal M(\mathcal J_b)\neq 0$, a mass-changing kernel vector lies in the radical of $U$ by Eq.~\eqref{eq:stationarity} and projects any negative plane onto $\mathcal V_0 = \ker d\mathcal M$ at zero cost ($e=0$). Otherwise $\mathcal V_0 = v_T^\perp$: splitting off $v_T$ removes one negative square if $c_M<0$, none if $c_M>0$, and at $c_M=0$ pairs $v_T$ with a unit-mass vector to form a hyperbolic plane whose restriction to $\mathcal V_0$ loses one strict negative square while leaving $v_T$ null. This fixes the restricted indices to $I-e$ and $I_{\mathrm{all}}-e$.

Third, to convert restricted negative planes into Cauchy growth, we show in the spherical-even sector that any finite negative form matrix in $\mathcal V_0$ is approximated by smooth, rapidly decaying velocities $2Nk$ via an equivariant logarithmic bolt-collar repair and an orbit stream-function shift (Supplement Section~I.4). Under linearized ADM evolution with maximal projection $z=\Pi k$, the velocity obeys $\ddot z = -\mathcal A z$ with $\mathcal A$ self-adjoint in the weighted kinetic norm $\|z\|_K^2 = 2\int_\Sigma N|z|^2 dV_\gamma$ and quadratic form $U(2Nz)$, establishing the Cauchy counts in Eq.~\eqref{eq:index} (Supplement Section~I.5).

Fourth, to identify Cauchy growth with future-regular modes $e^{st}h$, we inject physical right-half-plane solutions into the negative eigenspace of $\mathcal A$ at $-s^2$ using compactly supported divergence-free stresses (whose gauge-detection inverse relies on Delay's weighted Korn theory~\cite{Delay2010}, Sections~3--5, 8, and~9.3). The exceptional horizon frequency $s=\kappa$, where standard gauge adjustment of $h_{vv}$ degenerates, is resolved by applying $\partial_{v_+}-\kappa$ to the linearized expansion of an auxiliary null graph; vacuum Raychaudhuri cancels the explicit sources, leaving $J h_{vv}=0$ and hence $h_{vv}=0$ without secular gauge (Supplement Section~I.6.2). Conversely, coupling Warnick's large-shift inverse on an auxiliary stationary asymptotically AdS collar (\cite{Warnick2013}, Theorems~4.8--4.9) to the massive KK end inverse yields a meromorphic wave-gauge resolvent for $\operatorname{Re} s>0$; peeling off higher-pole gauge terms extracts independent physical modes whose stress residues match every negative eigenvector of $\mathcal A$ (Supplement Sections~I.6.3--I.6.4).

\begin{corollary}[Turning points and kernels]
\label{cor:turns}
Suppose $I=I_{\mathrm{all}}=1$ throughout a neighborhood of a simple mass maximum along a fixed-$L$ arm. If $T'>0$, then $N_{\mathrm{grow}}$ takes the values $1,0,0$ on the rising arm, at the maximum, and on the descending arm, respectively; if instead $T'<0$, crossing the mass maximum to the descending arm \emph{adds} a growing direction. At an ordinary temperature minimum with $M'>0$, one static negative square and the subtraction $e$ vanish simultaneously ($2-1\to 1-0$), leaving $N_{\mathrm{even}}$ unchanged (including at the minimum itself for a simple crossing). More generally, at any degenerate or joint stationary event, removing persistent translations and splitting $Q$ into its fixed-period kernel and invertible complement gives the strict index on each adjacent arm via the Schur-complement form $\operatorname{ind}_- D_s + \operatorname{ind}_-(A_s - B_s^* D_s^{-1} B_s)$ (Supplement Eq.~(I9)) applied in each symmetry sector before subtracting $e$ once.
\end{corollary}

\subsection{Horizon data, Coulomb tails, and tangents at turns}
\label{sec:tangent}

Let $Z$ be the normalized asymptotic circle coordinate and $\Omega_m$ the unit $m$-sphere area. Expanding $g_{tt}^{\mathrm{Lor}} = -1 + c_t/R^n + o(R^{-n})$ and $g_{ZZ} = 1 + c_z/R^n + o(R^{-n})$, the ADM integrals~\cite{EHO} and lapse flux give
\begin{equation}
\begin{aligned}
\mathcal M &= \Omega_m L(mc_t - c_z), \qquad
2\kappa A_B = n\Omega_m L c_t, \\
16\pi G_D L\mathcal T_{\mathrm{KK}} &= \Omega_m L(c_t - mc_z),
\end{aligned}
\label{eq:charges}
\end{equation}
whence the Smarr relation $mM = (m+1)TS + L\mathcal T_{\mathrm{KK}}$ and the fixed-$L$ first law $M'=TS'$. At any mass turn ($M'=0$),
\begin{equation}\begin{gathered}
S'=0,\quad c_t' = c_t(\log T)',\\ c_z' = mc_t',\quad L\mathcal T_{\mathrm{KK}}' = -(m+1)ST'.
\label{eq:turn}
\end{gathered}
\end{equation}
Tension $\mathcal T_{\mathrm{KK}}$ is conjugate to $L$, not an additional slice momentum. Where the horizon radius ratio varies, the branch tangent is physical and stationary in a common future chart, and Eq.~\eqref{eq:turn} exposes three structural features at turns:
\begin{itemize}
\item \emph{Missing Coulomb tail and velocity obstruction.} At a mass turn with $T'\neq 0$, Eq.~\eqref{eq:turn} forces $c_z' = mc_t(\log T)' \neq 0$. No periodic end-preserving gauge can remove this circle mean of $\delta g_{ZZ}$, so freezing spatial Coulomb data excludes the tangent even though it preserves every conserved charge. Its derivative energy beyond radius $R_0$ is finite, $O(R_0^{-n})$, whereas representing it formally as a velocity $q=2Nz$ costs a nonzero multiple of $\int^\infty R^{2-m}\,dR$, which diverges for $m\le 3$ ($D=5,6$). Independently of the asymptotic tail, any nonzero intrinsic horizon shape change also obstructs representing the tangent by a smooth velocity $2Nk$ up to gauge.
\item \emph{Zero-metric excitation.} By contrast, every strict growing direction in Theorem~\ref{thm:index} is excitable by smooth fixed-charge data with \emph{zero initial metric variation} ($q(0)=0$), freezing even all spatial Coulomb coefficients.
\item \emph{Joint stationary points.} If $M'=T'=0$, then Eq.~\eqref{eq:turn} yields $c_t'=c_z'=0$, so the leading asymptotic tail no longer separates the tangent; one must test mass neutrality of $\mathcal J_b$ and apply the Schur-complement rule of Corollary~\ref{cor:turns} (Supplement Section~I.3).
\end{itemize}

\subsection{Starting the count at a single geometry for \texorpdfstring{$D\ge 7$}{D>=7}}
\label{sec:single_member}

Theorem~\ref{thm:index} and Corollary~\ref{cor:turns} determine physical growth relative to the filled static index $I$ and the response $c_M$. In the first edition (v1.0.0~\cite{WenStringsV1}), the count was initialized by continuing from the uniform Gregory--Laflamme bifurcation (or, in $D=5$, via the orbit-annulus functional of Section~\ref{sec:d5}). We also include two analytic inputs (introduced in v1.1.0~\cite{WenStringsV11}) that anchor the spherical, circle-reflection-even count directly on a single geometry without following a branch or integrating into a one-parameter family.

Throughout this subsection, we restrict to the regular static, unboosted, transversely round ($SO(m+1)$-invariant), circle-reflection-symmetric vacuum black-string class of Section~\ref{sec:setting} with product spatial exterior topology (smooth doubled slice $\mathbb R\times S^m\times S^1$, one connected nondegenerate Killing horizon $B\simeq S^m\times S^1$, an orbit annulus, no additional rods or bubbles, primitive spatial circumference $L$, unit asymptotic clock, and the differentiated untwisted KK end of Supplement Section~C.1) in spacetime dimension $D\ge 7$ ($m=D-3\ge 4$, $n=D-4>2$). Full derivations are given in Supplement Part~C, Sections~C.1--C.4, Eqs.~(C1)--(C12).

\begin{proposition}[Tension and mass bounds]
\label{prop:tension}
On every regular member in the $D\ge 7$ class above,
\begin{equation}
0 \le c_z < \frac{c_t}{m}, \qquad
1 - m^{-2} < \frac{\mathcal M}{m\Omega_m L c_t} \le 1.
\label{eq:tension}
\end{equation}
If the sphere radius $R$ varies along the horizon $B$, then $c_z>0$ and the relative tension obeys $0 < L\mathcal T_{\mathrm{KK}}/M < 1/m$; the uniform product has $c_z=0$ and relative tension $1/m$.
\end{proposition}

In the KK phase diagram of Elvang, Harmark, and Obers~\cite{EHO}, the uniform product lies at relative tension $1/(d-2)$ in their notation ($d=D-1$). Proposition~\ref{prop:tension} places the stated class on or below this line and excludes zero tension. For comparison, earlier spinorial tension bounds use brane surface integrals~\cite{Traschen,Shiromizu}. Here the spinor lives on the complete spatial double, with periodicity along the string.

The two bounds in Eq.~\eqref{eq:tension} exploit the two circles differently (Supplement Sections~C.1--C.2). For the lower bound, correcting the odd circle-valued winding coordinate $Z$ to be harmonic on $g_E$ gives $\omega=dZ$ and $w=|\omega|^2$ satisfying the Bochner identity $\Delta_E w = 2|\nabla\omega|^2$ with $w = 1 - c_z/R^n + o(R^{-n})$, whence $w\le 1$ and $2\int_{g_E}|\nabla\omega|^2\,dV_E = n\beta\Omega_m L c_z$; equality $c_z=0$ makes $\omega$ parallel, forcing constant horizon radius. For the strict upper bound, reflecting the spatial metric across the totally geodesic horizon $B$ and extending $N$ oddly produces the smooth scalar-flat spatial double $\mathbb R\times S^m\times S^1$ with its periodic spatial spin structure. Minimizing covariant derivative energy yields a rough-harmonic spinor $\chi$ asymptotic to a unit constant spinor on the positive end and zero on the negative end. Applying the refined Kato inequality~\cite{CGH} in spatial dimension $m+2$ to $u = |\chi|^{m/(m+1)}$ yields $\Delta u \ge 0$ and $u \le v = (1+N)/2$. Equality cannot hold: at the negative end, equality would force $|\nabla_{Z_0}\chi| \sim \lvert d\lvert\chi\rvert\rvert/(m+1) \asymp R^{-(m+1-1/m)}$ along the unit spatial circle direction $Z_0$, whereas periodicity of the spatial circle (unlike the thermal circle, which contracts at the bolt) forces both $\partial_Z\chi$ and the spin connection in a periodic Cartesian spin frame to decay strictly faster for $n-1/m<\delta<n$. Thus $v-u\ge \epsilon(1-N)$ on the positive end for some $\epsilon>0$; comparing against the radial Dirac equation gives $(mc_t-c_z)/(4n) > (m+1)c_t/(4m)$, i.e., $c_z<c_t/m$, which combines with Eq.~\eqref{eq:charges} to yield Eq.~\eqref{eq:tension}.

\begin{proposition}[Constructive fixed-period negative direction]
\label{prop:trial}
On every regular member in the $D\ge 7$ class above, the spherical, circle-reflection-even static form $Q$ has at least one strict negative square ($I\ge 1$). Explicitly, with $K=\partial_\tau$, harmonic winding form $\omega=dZ$, and the even invariant solution of $\Delta_E V = m+1$ with $V = R^2/2 + O(R^{2-n})$, the decaying Euclidean symmetric two-tensor $q = K^\flat K^\flat + \omega\omega - (g_E - \nabla^2 V)$ satisfies
\begin{equation}
\frac{Q(q)}{\beta\Omega_m L} \le n\!\left[\left(\frac{3}{4}-\frac{n}{2}\right)c_t + \left(1+\frac{n}{2}\right)c_z\right] < 0,
\label{eq:trial}
\end{equation}
and removing its trace preserves strict negativity.
\end{proposition}

Proposition~\ref{prop:trial} adapts the one-circle bounded-Killing and Poisson-Hessian trial of Ozuch~\cite{Ozuch2026} (Sec.~3.3, Proposition~3.4 and Theorem~3.5). His higher-dimensional end has one asymptotic circle. Here there are two, and the spatial winding direction need not be Killing (Supplement Section~C.3). Because $\Delta_E V = m+1$ is constant, the Hessian identity gives $EH=0$ for $H=g_E-\nabla^2 V$, which cancels the constant end projectors of both $F_0=K^\flat K^\flat$ and $G=\omega\omega$ simultaneously so that $q=O(R^{-n})$ lies in the decaying derivative space. Exhaustion yields the negative outer boundary term $-n^2(c_t-c_z)/2$, diagonal energies $(3n/4)c_t$ and $nc_z - (\beta\Omega_m L)^{-1}\int_{g_E}|dw|^2\,dV_E/2$, and a nonpositive cross term controlled by $w\le 1$. By Eq.~\eqref{eq:tension}, $c_z/c_t < 1/(n+1) < (2n-3)/(2n+4)$ for all $n\ge 3$ ($D\ge 7$), making Eq.~\eqref{eq:trial} strictly negative; trace removal subtracts a nonnegative scalar gradient energy.

Proposition~\ref{prop:trial} guarantees the \emph{first} fixed-period negative square ($I\ge 1$) on any member of this $D\ge 7$ class without continuing from bifurcation (complementing the separate $D=5$ radius-profile bound $I\ge 1$ of Theorem~\ref{thm:d5}; $D=6$ is not covered by either single-member proof). Crucially, a strictly negative Euclidean direction is \emph{not} a physical growing mode: thick uniform strings ($r_h>r_{\mathrm{GL}}$) in $D\ge 9$ (Supplement Eq.~(O2)) and the small $D=14$ nonuniform arm of Theorem~\ref{thm:onset} satisfy $I=1$ yet have $N_{\mathrm{grow}}=0$, because the fixed-mass constraint removes that single negative square through $e=1$ in Eq.~\eqref{eq:index}.

To test at a single geometry whether $I=1$ holds together with $c_M<0$ (hence $e=1$ and $N_{\mathrm{even}}=0$), we hold the coordinate period $\beta$ fixed and vary the proper asymptotic thermal length by $\delta\log\beta_{\infty}=-\sigma$, so $\delta\log T=\sigma$. Writing $P_\tau = K^\flat K^\flat/N^2$ and denoting the smooth trace-free clock column by $e_{\mathrm{cl}}$ (distinguished from the mass subtraction $e$ of Theorem~\ref{thm:index} and the spatial orthonormal coframe $e^i$), define on decaying trace-free spherical-even fields $h\in\dot H^1_{E,\mathrm{tf},\mathrm{even}}$ and $\sigma\in\mathbb R$ the augmented quadratic form
\begin{equation}
\begin{gathered}
e_{\mathrm{cl}} = -2\!\left(K^\flat K^\flat - \frac{N^2}{D}g_E\right), \\
\mathcal C(h,\sigma) = \frac{Q(h+\sigma e_{\mathrm{cl}})}{\beta} + 4\kappa A_B\sigma^2.
\end{gathered}
\label{eq:clockform}
\end{equation}
By the Killing identity, the mixed term pairs $h$ with the Hardy-dual source
\begin{equation}
E e_{\mathrm{cl}} = 4\!\left[|dN|^2 P_\tau + dN\,dN + N^2 R_{0i0j} e^i e^j\right]_{\mathrm{tf}},
\label{eq:clocksrc}
\end{equation}
with spatial orthonormal indices $i,j$, while the pure-clock curvature contraction vanishes and $\int_\Sigma N^3|dN|^2\,dV_\gamma = \kappa A_B/4$ gives $Q(e_{\mathrm{cl}})/\beta = (6-4/D)\kappa A_B$. Retaining the \emph{positive} outer surface boundary term $+4\kappa A_B\sigma^2$ in Eq.~\eqref{eq:clockform} brings the full diagonal to $(10-4/D)\kappa A_B\sigma^2$ (Supplement Section~C.4).

\begin{proposition}[Augmented clock test and negative response]
\label{prop:clock}
On a regular member in the $D\ge 7$ class above, suppose that in the spherical, circle-reflection-even, time-even trace-free block of $\mathcal C$ in Eq.~\eqref{eq:clockform}, every subspace on which $\mathcal C$ is nonpositive has dimension at most one. Combined with the strictly negative fixed-clock trial~\eqref{eq:trial}, this implies that the fixed-clock restriction $Q$ has exact strict negative index $I=1$ and is invertible in the decaying derivative space of this block (in particular, $\mathcal J_b=\{0\}$), that the linear static response $v_T$ to $\delta\log T=1$ exists and is unique modulo gauge in this block, and that its mass change $c_M=\delta\mathcal M(v_T)$ satisfies
\begin{equation}
\begin{gathered}
\frac{Q(w)}{\beta} = -2n\Omega_m L\,\delta c_t, \\
c_M = n\Omega_m L(\delta c_t - c_t), \\
\mathcal C(w - e_{\mathrm{cl}}, 1) = -2c_M,
\end{gathered}
\label{eq:clockresp}
\end{equation}
where $w=h+e_{\mathrm{cl}}$ is the unique field in this affine space $Q$-orthogonal to the decaying block. Moreover, $-2c_M>0$, so $c_M<0$, and Theorem~\ref{thm:index} yields $e=1$ and $N_{\mathrm{even}} = I - e = 0$.
\end{proposition}

The proof (Supplement Section~C.4) directly ties the Schur complement of Eq.~\eqref{eq:clockform} to the mass subtraction of Theorem~\ref{thm:index}. Removing the trace from $q$ in Eq.~\eqref{eq:trial} preserves $Q(q_{\mathrm{tf}})<0$. Any nonzero element of the fixed-clock kernel would span a two-dimensional $\mathcal C$-nonpositive subspace with $(q_{\mathrm{tf}},0)$, so that kernel is trivial; since every element of the fixed-period kernel in $\dot H^1_E$ is automatically trace-free in Bianchi gauge, the spherical-even sector carries no asymptotic translations, and pure trace decouples nonnegatively, we obtain $\mathcal J_b=\{0\}$, Fredholm invertibility, and $I=1$. Solving for the unique $w = h + e_{\mathrm{cl}}$ $Q$-orthogonal to all decaying trace-free tests gives a decaying rough-harmonic---hence zero---divergence; restoring the constant trace $-2$ (subtracting $2g_E/D$) produces the Bianchi-gauge static vacuum response with unstripped background-frame time component $-2-\delta c_t/R^n+o(R^{-n})$ (the end gauge leaves the leading time Coulomb coefficient unchanged). Integrating by parts on an exhaustion leaves only the outer flux $Q(w)/\beta = -2n\Omega_m L\,\delta c_t$; adding $+4\kappa A_B = 2n\Omega_m L c_t$ and applying Eq.~\eqref{eq:charges} yields $\mathcal C(w-e_{\mathrm{cl}},1) = -2n\Omega_m L(\delta c_t - c_t) = -2c_M$. (Here $\mathcal C$ uses the $1/\beta$ normalization, twice the $1/(2\beta)$ normalization of $U$, and carries the opposite sign to $U(v_T)=c_M$; on the uniform product, $c_M=-n\mathcal M<0$ gives $\mathcal C(w-e_{\mathrm{cl}},1)=2n\mathcal M>0$.) Writing $h=\tilde h+\sigma(w-e_{\mathrm{cl}})$ diagonalizes $\mathcal C$ as $Q(\tilde h)/\beta - 2c_M\sigma^2$: because $(q_{\mathrm{tf}},0)$ already uses the single allowed nonpositive dimension, the Schur complement $-2c_M$ must be strictly positive, forcing $c_M<0$ and hence $e=1$, $N_{\mathrm{even}}=0$.

Three scope distinctions govern how Proposition~\ref{prop:clock} relates to the relative subtraction rule of Theorem~\ref{thm:index}:
\begin{itemize}
\item \emph{Single-member response versus branch slopes.} Equation~\eqref{eq:clockresp} determines $c_M$ at one geometry without integrating into a branch, agreeing with Eq.~\eqref{eq:cM} whenever $T'\neq 0$ along a regular fixed-$L$ arm.
\item \emph{Nonpositive versus negative dimension and degeneracies.} Proposition~\ref{prop:clock} bounds the dimension of any $\mathcal C$-\emph{nonpositive} ($\le 0$) subspace, not merely the strict negative index. At a mass extremum with $T'\neq 0$ and invertible fixed-clock block ($c_M=0$), the Schur complement $-2c_M$ vanishes and $(w-e_{\mathrm{cl}},1)$ spans a nonpositive plane with $(q_{\mathrm{tf}},0)$, so this strict test stops even though Theorem~\ref{thm:index} still gives $e=1$ and $N_{\mathrm{even}}=0$ when $I=1$ and $\mathcal J_b=\{0\}$. Likewise, a fixed-temperature kernel ($\mathcal J_b\neq\{0\}$) stops Proposition~\ref{prop:clock} and requires testing $d\mathcal M(\mathcal J_b)=0$ and applying Corollary~\ref{cor:turns}.
\item \emph{Invariant block versus unrestricted perturbations.} Proposition~\ref{prop:clock} acts exclusively on the spherical, circle-reflection-even, time-even trace-free block. It certifies $N_{\mathrm{even}}=0$ via Theorem~\ref{thm:index}, but implies \emph{no} unrestricted absence of growing modes ($N_{\mathrm{grow}}=0$), which requires separate control of circle-odd and noninvariant angular harmonics ($I_{\mathrm{all}}-I$, as in Theorem~\ref{thm:onset} and Supplement Part~O).
\end{itemize}

\section{Which dimension first admits no growth?}
\label{sec:dim}

\subsection{Rigorous local threshold at bifurcation}
\label{sec:onset}

Near the fundamental GL bifurcation at fixed $L$, expand the primitive nonuniform branch as $M/M_* = 1 + M_2 d^2 + O(d^4)$ and $\beta/\beta_* = 1 + \beta_2 d^2 + O(d^4)$.

\begin{theorem}[Local bifurcation threshold]
\label{thm:onset}
On the primitive nonuniform branch immediately off the fundamental Gregory--Laflamme bifurcation, the first spacetime dimension admitting no positive-exponent growing mode is $D=14$. This holds on sufficiently small open nonuniform neighborhoods; no explicit finite deformation radius is assigned.
\end{theorem}

The decisive proof combines three ingredients established in Supplement Part~O (Sections~O.1--O.6):
\begin{enumerate}
\item \emph{Crossing orientation.} The uniform GL seed has one negative square in the spherical-even sector (constant along the circle) and two physical neutral modes (cosine and sine) at $r_h/L = r_{\mathrm{GL}}/L$. On the deformed nonuniform arm, the odd sine is replaced by the winding circle translation, while fixed-reference Ricci--DeTurck Lyapunov--Schmidt reduction proves that the extra static negative square entering from the cosine has the sign of $-d\beta'(d)$ (Supplement Section~O.2). Meanwhile the mass subtraction $e$ depends on $M'/T'$, not on $\beta'$ alone.
\item \emph{Saddle-point enclosures.} In stream coordinates, the nonuniform metric branch satisfies a single scalar Euler equation (Supplement Eq.~(O3)) whose fourth-order solvability functional $\mathcal T_4$ is a saddle point in the second-order mean and double-harmonic responses $F_0,F_2$. Exploiting the shifted Legendre gap on zero-mean increments yields two-sided variational bounds on $\mathcal T_4$ purely from trial residuals (Supplement Eq.~(O8)). Evaluating these bounds with outward integer-polynomial arithmetic on the stored Chebyshev proposals \texttt{anc/computation/} (\texttt{raw/gl6.json}--\texttt{raw/gl14.json} for $D=6,\ldots,14$) and explicit rational/Bernstein bounds (for $D=5$) rigorously encloses $(\Lambda_*, M_2, \beta_2)$ (Supplement Section~O.5), yielding the signs in Table~\ref{tab:onset}.
\item \emph{Unrestricted angular positivity in $D=14$.} The uniform angular comparison (Supplement Eq.~(O1)) controls all sphere degrees $\ell\ge 2$ from $\ell=2$, and direct factor estimates prove that on the $D=14$ product (indeed for all $m\ge 6$, i.e., $D\ge 9$) all noninvariant harmonics are strictly positive modulo asymptotic translations (Supplement Sections~O.1--O.2). By norm continuity, $I_{\mathrm{all}}=1$ with translation-only radical and $c_M<0$ on a small nonuniform $D=14$ arm, so Theorem~\ref{thm:index} gives $N_{\mathrm{grow}}=0$. For $D\le 13$, the lower bound $N_{\mathrm{even}}=1$ already establishes growth.
\end{enumerate}

\begin{table}[!tbp]
\caption{\label{tab:onset}Rigorous signs and local growing-mode counts on a sufficiently small nonuniform arm immediately off the fundamental GL bifurcation (Theorem~\ref{thm:onset}; exact enclosures in Supplement Section~O.5). The static crossing sign flips at $D=13$, one dimension before $M_2$ flips at $D=14$.}
\begin{ruledtabular}
\begin{tabular}{cccccc}
$D$ & $M_2$ & $\beta_2$ & $I$ & $e$ & $N_{\mathrm{even}}$ \\
\colrule
$5\text{--}12$ & positive & positive & 2 & 1 & 1 \\
13 & positive & negative & 1 & 0 & 1 \\
14 & negative & negative & 1 & 1 & 0
\end{tabular}
\end{ruledtabular}
\end{table}

Table~\ref{tab:onset} resolves an apparent mismatch in the phase-transition literature: the static index crossing changes from $I=2$ to $I=1$ between $D=12$ and $D=13$, whereas the mass coefficient $M_2$ changes sign between $D=13$ and $D=14$, connecting Sorkin's critical dimension~\cite{Sorkin2004} directly to the physical growing count. Our finite-dimensional enclosures reproduce the $D=5$ thermodynamic signs of Gubser~\cite{Gubser2001}, employ the mean/double-harmonic quartic structure related to Kol and Sorkin~\cite{KS2006}, and match the unit-horizon radial negative eigenvalues of Asnin \emph{et al.}~\cite{Asnin2007} within $10^{-5}$. Crucially, Theorem~\ref{thm:onset} avoids extrapolating the large-$D$ $1/n$ expansion of Emparan \emph{et al.}~\cite{Emparan2018}: at $n=10$ ($D=14$; their Eq.~(2.2)), the leading two terms in their stability coefficient cancel, leaving $0.03654$ through $n^{-3}$ from which the $n^{-4}$ term subtracts $0.03268$ (Supplement Section~N.6.1), providing no certified sign bound on the remainder.

\begin{figure*}[!tp]
\IfFileExists{Result.pdf}{\includegraphics[width=\linewidth]{Result.pdf}}{}
\caption{\label{fig:turns}Finite-deformation numerical estimates in $D=12$ and $D=13$ as functions of horizon distortion $\lambda = (R_{\max}/R_{\min}-1)/2$ (with $d=\frac{1}{2}\log(1+2\lambda)$), showing discrete sample points, thermodynamic turning-point brackets, the second weighted spherical-even static level $\mu_2$, and the inferred fixed-charge count $N_{\mathrm{even}}=I-e$ (Supplement Sections~N.1--N.2; data in \texttt{anc/computation/}). In $D=12$, the temperature minimum is bracketed by $\lambda\in[0.2584,0.2585]$ (interpolated root $0.258454$), where $\mu_2$ crosses from $-0.000123$ to $+0.000105$ and $I-e$ shifts from $2-1=1$ to $1-0=1$; the mass maximum is bracketed by $\lambda\in[0.3319,0.3320]$ (interpolated root $0.331943$, with $\mu_2\approx +0.2465$ to $+0.2469$ and $T'>0$), giving candidate last loss $1\to 0$ (side samples $\lambda=0.30, 0.35$). In $D=13$, no temperature turn is detected and the mass maximum is bracketed by $\lambda\in[0.13515,0.13516]$ (interpolated root $0.135154$, with $\mu_2\approx +0.1536$ and $T'>0$), giving candidate last loss $1\to 0$ (side samples $\lambda=0.12, 0.15$). Plotted values represent discrete numerical estimates at the sampled backgrounds rather than certified continuous bounds.}
\end{figure*}

\subsection{Finite distortion in \texorpdfstring{$D=11$--$14$}{D=11-14} and numerical caveats}
\label{sec:numerics}

Whereas Theorem~\ref{thm:onset} is rigorous near bifurcation, locating the last loss at finite distortion in $D<14$ relies on numerical background construction and spectral discretization (Supplement Part~N, Sections~N.1--N.6; data and scripts in \texttt{anc/computation/}). Using compactified conformal coordinates~\cite{Wiseman2002} with Lobatto radial collocation and warped half-circle cosine interpolation, we compute finite-deformation backgrounds and fixed-$L$ tangents, independent weighted static-form inertias $\mu_i$ (using the positive denominator $\int |h|^2 r^{-2} e^{-2B} dV_g$, so $\mu_i$ are weighted static levels rather than temporal exponents), and two independent mass-corrected constrained trials that use the background and tangent without static perturbation eigenfunctions: the horizon-Jacobi displaced conformal trial (Supplement Eq.~(I20)) and the bulk radius-moment bound $f=r^{-n}$ (Supplement Eqs.~(I21)--(I23)).

Figure~\ref{fig:turns} and Table~\ref{tab:finite} summarize the finite-distortion findings. In $D=12$, the temperature minimum is bracketed by $\lambda\in[0.2584,0.2585]$ (interpolated root $0.258454$) where $I-e$ changes from $2-1$ to $1-0$, leaving one growing mode; the mass maximum is bracketed by $[0.3319,0.3320]$ (estimate $0.331943$, peak $M/M_*\approx 1.127049$, $L\mathcal T_{\mathrm{KK}}'/M\approx -0.175$, $T'>0$), where $I=1$ persists and $e$ switches from $0$ to $1$, yielding a candidate last loss. In $D=13$, no temperature turn is detected and the mass maximum is bracketed by $[0.13515,0.13516]$ (estimate $0.135154$, peak $M/M_*\approx 1.021821$, $L\mathcal T_{\mathrm{KK}}'/M\approx -0.490$, $T'>0$), likewise switching $I-e$ from $1-0$ to $1-1=0$. In both dimensions, the horizon-Jacobi and bulk-moment trials independently verify negative fixed-mass energies on the rising sides ($\lambda=0.30, 0.3319$ in $D=12$; $\lambda=0.12, 0.13515$ in $D=13$) and change sign across the mass brackets (Supplement Section~N.4). The turning-point locations, peak $\beta/L$ values ($0.675693$ in $D=12$, $0.635617$ in $D=13$), and isometry-preserving counts agree in sign with Figueras, Murata, and Reall~\cite{FMR2012} (Sections~2.2.1--2.2.6, Fig.~9), though our ordinary negative eigenvalues multiplied by $\beta^2$ differ from their Fig.~9 product limits by a factor of roughly four whose origin is unknown (Supplement Section~N.6.1). At $D=14$, $\lambda=0.135$ ($M/M_*=0.95848$), no growing mode is detected.

\begin{table*}[!tp]
\caption{\label{tab:finite}Finite-deformation numerical observations at fixed primitive circumference $L$ (Supplement Sections~N.1--N.4; data in \texttt{anc/computation/}). Coordinates are distortion $\lambda$; at both mass peaks $T'>0$ and the second weighted static level $\mu_2$ is strictly positive at both bracket endpoints.}
\begin{ruledtabular}
\begin{tabular}{cp{0.46\textwidth}p{0.40\textwidth}}
$D$ & Observation at fixed circumference & Physical interpretation \\
\colrule
11 & Growth at $\lambda=0.33$ and $0.75$. At $\lambda=0.75$, second weighted level $\mu_2\approx -1.423$; horizon-Jacobi trial $U(v-Hw)\approx -0.007106<0$. & At least one growing mode survives subtraction. An apparent stable window stemmed from inadequate bolt-collar and angular resolution. \\
12 & Temperature minimum near $\lambda=0.258454$ (bracket $[0.2584,0.2585]$). Mass maximum bracketed by $[0.3319,0.3320]$, estimate $0.331943$, $L\mathcal T_{\mathrm{KK}}'/M\approx -0.175$. Side samples $0.30, 0.35$. & Temperature turn shifts $I-e$ from $2-1$ to $1-0$, preserving one mode; mass maximum is the candidate last loss ($1-0\to 1-1$). \\
13 & Mass maximum bracketed by $[0.13515,0.13516]$, estimate $0.135154$, $L\mathcal T_{\mathrm{KK}}'/M\approx -0.490$. Side samples $0.12, 0.15$. & Candidate last loss at the mass peak with no intervening temperature turn required. \\
14 & No growth detected at $\lambda=0.135$, with $M/M_* = 0.95848$. & Equal-mass uniform comparator is thinner than $r_{\mathrm{GL}}$ and unstable.
\end{tabular}
\end{ruledtabular}
\end{table*}

\emph{Uncommon resolution bias in $D=11$.}---At $D=11$, $\lambda=0.75$, two uniform-angle conjugated discretizations initially reported positive second weighted levels ($+0.531$ and $+0.205$), creating a false stability window. Even after neck-adapted angular remapping, two refinements keeping $0\le y\le 0.065$ as a single degree-7 radial element yielded $-1.03031$ and $-1.03111$, agreeing to $0.0008$ while sharing a common bias of $\approx 0.392$. Isolating error sources at fixed background reveals a quadrature shift of $-0.0783$ and a bolt-collar radial trial enlargement shift of $-0.3135$, converging to $\mu_2\approx -1.423$, while changing only the angular trial map ($q=0\to w=0.87$) at \emph{fixed physical angular quadrature nodes} reverses $+0.33268$ to $-0.09520$ (Supplement Section~N.3). Independently, the horizon-Jacobi mass-corrected tangent test gives $U(v-Hw)\approx -0.007106 < 0$ despite $a_T<0$, tolerating a Jacobi residual up to $\epsilon_*\approx 0.0418$ against a measured strong residual $\le 1.27\times 10^{-11}$ (Supplement Section~N.4.1). Thus at least one growing direction persists at $D=11$, $\lambda=0.75$.

\emph{Numerical caveats and missing complement bounds.}---Four limitations distinguish the finite-distortion evidence in $D=12,13$ from a proof (Supplement Sections~N.1.2, N.2.2, and~N.5; Part~K, Calculations, Section~2):
\begin{enumerate}
\item \emph{No uniform background inverse.} Displaced constraint diagnostics $C_{\mathrm{mix}}, C_{\mathrm{diff}}$ (below $8.9\times 10^{-7}$ on the refined $D=12$ mass bracket and $2.8\times 10^{-6}$ on $D=13$) and bolt constancy probe distinct discretizations (at $D=11$, $\lambda=0.75$, refining the grid reduced $C_{\mathrm{diff}}$ tenfold while increasing bolt-range error), and no rigorous nonlinear inverse estimate certifies the collocated backgrounds.
\item \emph{Unenclosed infinite complement and remote tail.} The inverse-square weight of Section~N.2 is noncompact in $\dot H^1_E$. Switching to the compact relative denominator $W_c = 2|\mathrm{Rm}_g| + e^{-2B}r^{-n-2}$ (Supplement Eq.~(N3)), a direct min-max bound $\theta_i^{-1}\le \theta_{h,i}^{-1}+C^2$ (Liu~\cite{Liu2019}, Theorem~3.1, (9)--(11); see also~\cite{Arxiv2607}, Theorem~2.2, (2.4)) would demand $C^2<d_2 = 1-\theta_{h,2}^{-1}$. Isolating the nearly neutral Ritz vector $u_2$ relaxes this to the split criterion $\eta^2/d_2 + C^2/d_3 < 1$ (Supplement Eq.~(N4)). Adding the first omitted circle harmonic per polarization exceeds $d_2$ by factors of $55$ ($D=12$, $\lambda=0.332$) and $114$ ($D=13$, $\lambda=0.13515$), yet passes the split test ($0.578$ and $0.763$). Because this tests only one added harmonic inside the same assembled matrix, it explains how large projection errors can coexist with tiny $\theta_{h,2}$ drift without certifying the infinite omitted radial, periodic, or remote-tail spectrum.
\item \emph{Noninvariant scalar channels.} Tensor and vector dynamical modes are rigorously excluded on every regular string by weighted warped-product wave and Maxwell--Proca energies (Kodama, Ishibashi, and Seto~\cite{KIS2000}, Section~II, (23) and~(33)--(37); Supplement Section~N.2.2). All ten low channels of Supplement Eq.~(O1) were inventoried numerically at the $D=12,13$ samples (finding only translations near zero and zero inertia below shift~6 in all 56 remaining channel matrices), but higher scalar truncations remain uncertified.
\item \emph{Interval gaps and global minimum.} Pointwise side samples do not bound every intervening member against simultaneous kernels. Accordingly, $D=12$ is the lowest numerical example obtained here; the global minimum dimension for finite-deformation stability remains unknown, especially given known multi-turn structures in $D=5,6$~\cite{KA2016} and unexamined branches in $D=5\text{--}11$. Applying Proposition~\ref{prop:clock} to either candidate of Refs.~\cite{WenStringsV1,WenStringsV11} would require both an exact regular background and a nonpositive-dimension bound for the full augmented invariant form.
\end{enumerate}

\subsection{Equal-mass modal coexistence pairs}
\label{sec:pairs}

At fixed $(M,L)$, the uniform black string has horizon radius $r_h^n = 16\pi G_D M/(m\Omega_m L)$, hence $r_h/r_{\mathrm{GL}} = (M/M_*)^{1/n}$, and fractional entropy difference $S/S_U - 1 = (S/S_*)(M/M_*)^{-m/n}-1$. For $D\ge 9$, the product count (Supplement Eq.~(O2)) proves zero growing modes on the thick side $r_h > r_{\mathrm{GL}}$. Table~\ref{tab:pairs} lists two descending-arm samples in $D=12$ and $D=13$ whose equal-mass uniform partners lie on the thick, linearly stable side. These are numerical candidates for \emph{modal} coexistence at identical horizon topology and conserved charges. Their KK tensions differ, and the nonuniform entropy remains below the uniform entropy at both points; the equal-area crossings reported near $\lambda=0.733$ ($D=12$) and $0.192$ ($D=13$)~\cite{FMR2012} lie farther along the branches. By contrast, the rigorous small-$d$ arm in $D=14$ has $M<M_*$ and overlaps thin, unstable uniform strings.

\begin{table}[!tbp]
\caption{\label{tab:pairs}Numerical candidates for equal-mass, equal-circumference modal coexistence between a descending-arm nonuniform string (zero detected growth) and a thick uniform string ($r_h>r_{\mathrm{GL}}$, rigorously free of growth).}
\begin{ruledtabular}
\begin{tabular}{ccccc}
$D$ & $\lambda$ & $M/M_*$ & $r_h/r_{\mathrm{GL}}$ & $S/S_U - 1$ \\
\colrule
12 & 0.35 & 1.12672962 & 1.01502669 & $-0.00060564$ \\
13 & 0.15 & 1.02121810 & 1.00233563 & $-0.00003814$
\end{tabular}
\end{ruledtabular}
\end{table}

\section{The exact five-dimensional alternative}
\label{sec:d5}

In five dimensions ($m=2$, $n=1$), we replace the general upper bound of Eq.~\eqref{eq:index} with an exact unrestricted count. Consider regular nonuniform continuations from the fundamental GL seed on which a \emph{strict oriented stream chart} holds globally along the path: the stream coordinates $\xi = \log\sqrt{aR^2}$ and $z$ ($a=N/\kappa$, $dz=\sqrt{3}R^2 *_o da$) form a single global cylinder $-\infty<\xi<\infty$ from bolt to KK end bounded on the reflection half by the two marked waist and bulge edges with no additional rods, the positive branch $v>0$ holds in the stream reduction (Supplement Eq.~(O3) and Section~F.3.1), and the oriented Jacobian satisfies $*_o(da\wedge dR)>0$ (equivalently $u_z>0$) throughout the open reflection half oriented from waist to bulge. This is a geometric hypothesis on the background continuation, strictly stronger than monotonicity of a branch parameter, while perturbations remain completely unrestricted.

\begin{theorem}[Exact five-dimensional count]
\label{thm:d5}
On every regular five-dimensional nonuniform string reached along a strict-stream-chart continuation from the fundamental GL seed,
\begin{equation}\begin{gathered}
I \ge 1, \qquad I_{\mathrm{all}} = I + 3I_1, \\ N_{\mathrm{even}} = I - e, \qquad N_{\mathrm{grow}} = I - e + 3I_1.
\label{eq:d5count}
\end{gathered}
\end{equation}
Consequently, the necessary and sufficient criterion for zero growing modes is
\begin{equation}
N_{\mathrm{grow}} = 0 \;\Longleftrightarrow\; I=1,\;\; dM(\mathcal J_b)=0,\;\; c_M\le 0,\;\; I_1=0.
\label{eq:d5zero}
\end{equation}
\end{theorem}

In particular, dipole instabilities can enter or leave only in triplets of three real polar harmonics; losing a \emph{single} last growing direction must occur in the spherical-even sector. An interval assertion of zero growth requires checking $I_1=0$ on both sides, and at a regular branch point Eqs.~\eqref{eq:d5count}--\eqref{eq:d5zero} govern the parent and any arm retaining the symmetry and strict chart, not symmetry-breaking branches.

The proof of Theorem~\ref{thm:d5} (Supplement Part~F, Sections~F.1--F.9) combines five five-dimensional mechanisms:
\begin{enumerate}
\item \emph{Uniform comparator.} A dedicated $D=5$ Schwarzschild angular form estimate paired with the rational radial enclosure gives $N_U = 2\#\{j\ge 1 : j r_h/L < r_*\}$ with $r_h = 2G_5 M/L$ and $0.139445258925067961 < r_* = r_{\mathrm{GL}}/L < 0.139445258925067979$ (Supplement Section~F.2). Modal coexistence in $D=5$ therefore requires Eq.~\eqref{eq:d5zero} together with $2G_5 M/L^2 \ge r_*$.
\item \emph{Odd spherical exclusion.} Positivity of $h=\partial_z U_0 > 0$ on the open reflection half yields a Jacobi quotient identity forcing every odd fixed-period kernel element to be proportional to $h$ and hence to the harmonic winding translation (Supplement Section~F.3). Constant nullity one from the GL seed keeps the odd spherical static index equal to zero along the entire continuation.
\item \emph{Axial and higher polar exclusions.} Every axial block ($\ell\ge 1$) reduces by an angular gauge shift to a strictly nonnegative curvature-plus-mass action on the three-base (cf.\ Ishibashi and Kodama~\cite{IK2011}; Supplement Section~F.4.1). For polar harmonics $\ell\ge 2$, pulling out the sphere conformal factor $R^2$ and applying a weighted Bochner identity with the positive Hardy weight $(1-|dR|^2)/R$ yields $\int[j-6+\frac{107}{24}(1-|dR|^2)]|p|^2 d\omega \le 0$ for any fixed-period kernel ($j=\ell(\ell+1)\ge 6$), killing all $\ell\ge 2$ kernels and preserving zero static index by Fredholm continuity (Supplement Section~F.4.2). The argument stops precisely at $\ell=1$, where no trace-free sphere tensor equation exists.
\item \emph{Charge-corrected dipole realization.} For each real polar dipole harmonic $Y$, the equivariant collar repair is followed by a weighted scalar stream-function shift solving the momentum constraint with the spherical gradient retained, and by subtracting the physical transverse boost $Gl$ ($l=RY$, whose ADM momentum flux equals $M$) to restore zero linear momentum without changing $U$ (Supplement Section~F.5). Saturating the unrestricted upper bound realizes all $3I_1$ dipole modes as smooth Cauchy growth and future-regular modes. At the GL seed, only the persistent transverse translation lies in the dipole kernel, so $I_1=0$ on an open initial interval.
\item \emph{Orbit-annulus reduction and $I\ge 1$.} In $D=5$, cutting off the constant mean radial shift in isothermal orbit coordinates costs $O(R_0^{-1})$ in squared derivative norm (unlike $O(R_0^{m-3})$ in higher dimensions, where an extra compact anisotropy parameter $q_c$ is required; Supplement Section~I.9). Thus $N_{\mathrm{even}}$ is the exact index of a single repaired relative-radius profile $f$ subject to one unweighted mass moment $a(f)=\int_\Sigma \rho f\,dV_\gamma = 0$, or equivalently of an unconstrained local three-function functional $\mathcal L(f,\phi,\chi)$ (Supplement Section~F.8). Evaluating the upper form on $f=R^{-1}$ immediately yields $-\mathfrak m_2 < 0$, proving $I\ge 1$ on every regular member (compare the ballooning TT test of Gibbons, Hartnoll, and Pope~\cite{GHP2002}, here supplemented by the exact mass row and constraint repair, and complementing the $D\ge 7$ two-circle certificate of Proposition~\ref{prop:trial}). Two profiles $f_1=R^{-1}, f_2=R^{-2}$ yield the purely background-moment criterion $\mathfrak m_2\mathfrak m_4/\mathfrak m_3^2 > 64/45 \implies N_{\mathrm{even}}\ge 1$ (Supplement Section~F.9).
\end{enumerate}

The zero-frequency behavior of the dynamical operator in $D=5$ requires separate analysis because the massive KK end inverse and the nonzero divisor $1/s_i$ in Section~\ref{sec:index_thm} degenerate at $s=0$.

\begin{proposition}[Trivial kinetic zero kernel]
\label{prop:kerA}
On every regular five-dimensional vacuum black string, the self-adjoint projected velocity operator in the spherical, circle-reflection-even realization satisfies $\ker\mathcal A = \{0\}$.
\end{proposition}

Although zero remains a continuum edge (Wen~\cite{WenPinch}, Appendix~B), Proposition~\ref{prop:kerA} rules out any kinetic $L^2$ zero eigenvector (Supplement Section~F.7): a graph limit $q=2Nz$ gives a weak Euclidean Einstein solution whose only possible bolt singularity is a constant angle defect removable by time scaling, after which analyticity on the Einstein background (DeTurck and Kazdan~\cite{DK1981}, Theorem~5.2) and normal induction force vanishing on a bolt collar, global gauge $q=\mathcal L_X\gamma$, and vanishing kinetic pairing. A static threshold can nevertheless alter the strict index by crossing through the continuum edge.

A direct one-dimensional check on the five-dimensional uniform string at $L=4\pi r_h$ also illustrates why holding the perturbation class fixed is essential (Supplement, Part~K, Spectrum, Section~5, Eq.~(S10), using the spherical-gauge radial operator of Collingbourne~\cite{Collingbourne2020}, Section~3, with the corrected $r^3$ reconstruction denominator). For $b=(2\pi j r_h/L)^2$, the fundamental $|j|=1$ ($b=1/4$) has $\int_1^\infty V\,dx = 4/75 > 0$ and a one-condition Hardy upper bound $\le 0.49$, certifying exact negative index one in each fundamental phase (cosine and sine), whereas every $|j|\ge 2$ ($b\ge 1$) is nonnegative by ground-state factorization with $g=e^{-(x-1)/2}$. Restricting to data invariant under a half-period translation removes both growing modes while keeping mass, charges, and $L$ unchanged, leaving a nonnegative spherical radial operator whose essential spectrum still reaches zero.

\emph{Two ends and the open middle.}---Immediately off the GL bifurcation, Theorem~\ref{thm:d5} and the $D=5$ enclosures of Supplement Section~O.5.2 ($1.3709<M_2<1.6777$, $0.9630<\beta_2<1.2695$) prove that $I=2$, $e=1$, and $I_1=0$, hence $N_{\mathrm{grow}}=1$ on a common initial interval (Supplement Section~F.10.1). Remarkably, throughout a common initial interval where $N_{\mathrm{grow}}=1$, the \emph{entire} mean-zero harmonic conformal trial class has strictly positive constrained energy: rational Riccati and Bernstein polynomial enclosures prove $3\Lambda^2/J - 2 \in [0.00178654, 0.00204461] > 0$ at GL (separating $k_*\simeq 0.87616$ from the conformal sign-change point near $0.8745$ found by Figueras, Murata, and Reall~\cite{FMR2011}, Section~2, Eq.~(14) and Table~1; Supplement Section~F.11).

At the opposite, strongly pinched end, inserting the marked string annular, cap, and exterior metric estimates of Wen~\cite{WenPinch} (Sections~1.1--1.2, Eq.~(4), with waist radius $\epsilon=R_{\min}\to 0$) into our background moments yields $\mathfrak m_2\asymp 1$, $\mathfrak m_3=O(1+|\log\epsilon|)$, and $\mathfrak m_4\gtrsim \epsilon^{-1}$, so $\mathfrak m_2\mathfrak m_4/\mathfrak m_3^2\to\infty$ (Supplement Section~F.10.2). Thus $N_{\mathrm{even}}\ge 1$ holds eventually on every covered pinching tail, independently of response sign or kernel dimension. Between these two ends, published numerical explorations---the two negative modes found by Headrick, Kitchen, and Wiseman~\cite{HKW2009} (Section~4.5, Fig.~10), the higher turns resolved by Kalisch and Ansorg~\cite{KA2016} (Figs.~6--9), and the late-cycle oscillation fit of Kalisch, Moeckel, and Ammon~\cite{KMA2017} (Eqs.~(25)--(28), Fig.~8, Table~1, whose phase offset $\Delta X\simeq 0.06253$ places the temperature turn after the mass turn, the ordering that \emph{adds} a mode at an ordinary mass extremum)---leave open whether the four conditions in Eq.~\eqref{eq:d5zero} ever hold simultaneously on an intervening regular $D=5$ string (Supplement Section~F.12).

\section{Loss of global smallness at the uniform first threshold}
\label{sec:threshold}

Sections~\ref{sec:index}--\ref{sec:d5} settle linear modal growth away from the bifurcation point, and show that on the uniform product of horizon radius $r_h$ and primitive circumference $L$, the complete count of positive-exponent vacuum modes for $D=5$ or $D\ge 9$ is
\begin{equation}
N_{\mathrm{grow}} = 2\,\#\{j\ge 1 : 2\pi j r_h/L < k_*\},
\label{eq:prodcount}
\end{equation}
where $-\Lambda_* = -k_*^2$ is the unique negative monopole eigenvalue of the unit-radius Euclidean Schwarzschild factor (for $6\le D\le 8$, Eq.~\eqref{eq:prodcount} gives the exact rotationally invariant count and an unrestricted lower bound; Supplement Section~O.2 and Part~K, Spectrum, Sections~2--3). At the \emph{exact uniform first Gregory--Laflamme threshold}
\begin{equation}
\frac{2\pi r_h}{L} = k_* = \sqrt{\Lambda_*}, \qquad x_* = \frac{r_{\mathrm{GL}}}{L} = \frac{k_*}{2\pi},
\label{eq:exactgl}
\end{equation}
fixing the ADM mass removes the single homogeneous negative direction via $U(v_T,v_T) = -n\mathcal M_* < 0$ while keeping the homogeneous sector itself. Consequently, on the critical uniform string in $D=5$ or $D\ge 9$, the marginally outer trapped surface (MOTS) is strictly stable, the fixed-mass quadratic potential is nonnegative across all spatial harmonics, the self-adjoint projected velocity operator satisfies $\mathcal A \ge 0$, and \emph{no vacuum mode grows exponentially} ($N_{\mathrm{grow}}=0$; Supplement, Part~K, Spectrum, Section~3, Eqs.~(S4)--(S6)).

Yet spectral nonnegativity at $x=x_*$ does not imply nonlinear stability. The fundamental cosine and sine perturbations survive as physical static zero modes changing the intrinsic horizon radius (a circle translation of the uniform product itself gives zero), and the linear conserved energy controls only a quotient by those neutral directions. We now prove that in spacetime dimensions $D=9,\ldots,13$, arbitrarily small \emph{exact} fixed-mass, fixed-circumference time-symmetric initial data lose all-time smallness in a specified strong exterior topology---including the possibility that regular exterior continuation fails---driven by a fourth-order area surplus and a strictly signed cubic canonical-momentum drift.

\subsection{Quartic area surplus at exact mass and circumference}
\label{sec:quartic}

Let $a$ denote the signed shape coordinate reversed by half-period circle translation and equal on the nonuniform equilibrium family to half the logarithm of the ratio of the two marked reflection horizon radii (agreeing with $d$ on the positive arm of Section~\ref{sec:onset}). Write $u = (M-M_*)/M_*$. Along the uniform and nonuniform static families at fixed primitive circumference $L$,
\begin{equation}
\begin{gathered}
u_N(a) = p a^2 + O(a^4), \qquad \frac{\beta_N(a)}{\beta_*} = 1 + b a^2 + O(a^4), \\
\frac{\beta_U(u)}{\beta_*} = (1+u)^{1/n},
\end{gathered}
\label{eq:localexp}
\end{equation}
where $p = M_2$ and $b = \beta_2$ in the notation of Section~\ref{sec:onset}.

To compare the two families inside a common smooth surface of exact fixed-$L$ time-symmetric vacuum initial data, work on the smooth spatial double across the totally geodesic horizon cut $B$ with transverse $SO(m+1)$ symmetry and circle reflection (Supplement, Part~K, Proofs, Section~1). Add the uniform and nonuniform equilibrium spatial metrics on this manifold, subtract their common critical metric at $(0,0)$, and multiply by the conformal factor $\phi^{4/m}$ solving
\begin{equation}
-\frac{4(m+1)}{m}\Delta_{\mathrm{seed}}\phi + R_{\mathrm{seed}}\phi = 0, \qquad \phi\to 1
\label{eq:confseed}
\end{equation}
at both ends. Because each pure equilibrium seed is scalar flat, the cross curvature source decays as $O(r^{-2n-2})$ in radial volume $O(r^{n+1})\,dr$ (and likewise after parameter differentiation), so the decaying Laplace inverse produces a smooth conformal factor with differentiable Coulomb mass integral and $\phi\equiv 1$ along both equilibrium axes by uniqueness. Since the uniform product has nonzero mass derivative at $M_*$, we replace its seed parameter by the exact ADM mass offset $u$, set the extrinsic curvature $K=0$ to fix all linear and angular momenta to zero, and retain primitive circumference $L$ and a totally geodesic throat $B$.

Set $F(a,u) = [S(a,u) - S_U(M)]/(\beta_* M_*)$, where $S = A_B/(4G_D)$ is the initial throat entropy. By the integrated scalar constraint and equilibrium first law, $F_a = 0$ and $F_u = (\beta - \beta_U)/\beta_*$ along both equilibrium curves. Integrating along the nonuniform equilibria $u = u_N(a)$ gives the standard equilibrium entropy difference, whereas using evenness in $a$ and $F(0,u)=0$ (whence $F_{uu} = O(a^2)$ uniformly near the product) to move horizontally to the \emph{fixed critical mass} $u=0$ reverses the leading quartic sign (Supplement, Part~K, Proofs, Section~1, Eq.~(1)):
\begin{align}
\frac{S_N(a) - S_U(M_N(a))}{\beta_* M_*} &= -B_4 a^4 + O(a^6), \label{eq:eqdiff} \\
\frac{S(a,M_*) - S_*}{\beta_* M_*} &= +B_4 a^4 + O(a^6), \label{eq:fixeddiff}
\end{align}
with the quartic coefficient
\begin{equation}
B_4 = \frac{1}{2} p\, d_\beta, \qquad d_\beta = \frac{p}{n} - b.
\label{eq:B4}
\end{equation}
The sign reversal between Eqs.~\eqref{eq:eqdiff} and~\eqref{eq:fixeddiff} is essential. Equation~\eqref{eq:eqdiff} compares two equilibria at a mass varying with $a$ (related to the microcanonical Landau analysis of Kol and Sorkin~\cite{KS2006}); below $D=14$ it is negative because the nonuniform equilibrium has lower entropy than the equal-mass uniform string. Equation~\eqref{eq:fixeddiff} instead tests nearby off-equilibrium initial data at \emph{exact} mass $M_*$ against the critical uniform string, where the linear tangent is the physical GL cosine (whose first area variation vanishes by $2\kappa_*\delta A = \delta\mathcal M = 0$), and yields a strictly positive quartic area surplus whenever $B_4 > 0$.

By the fixed-length stream relations of Supplement Eq.~(O7) (and Part~K, Spectrum, Section~4, Eq.~(S8)),
\begin{equation}
d_\beta = \frac{p}{n} - b = \frac{[2n(m+1)]^2}{m} Z_2 > 0
\label{eq:dbeta}
\end{equation}
analytically in every dimension $D\ge 5$, where $Z_2 > 0$ is proportional to the weighted square integral of the normalized radial GL monopole. Consequently, the sign of $B_4$ is governed solely by $p = M_2$: it is strictly positive for $D=5,\ldots,13$ and reverses to strictly negative at $D=14$. Propagating the rigorous static enclosures of Supplement Section~O.5 through outward exact rational arithmetic (evaluating at the extremizing corners since $\partial_p B_4 = p/n - b/2 > 0$ throughout each enclosure box; Supplement, Part~K, Calculations, Section~1) yields the certified interval bounds in Table~\ref{tab:b4}. Unlike the finite-distortion numerical candidates of Tables~\ref{tab:finite}--\ref{tab:pairs}, every entry in Table~\ref{tab:b4} is a proved enclosure of the exact Taylor coefficients at the bifurcation (assigning no finite convergence radius).

\begin{table*}[t]
\caption{\label{tab:b4}Proved outward rational enclosures at the exact uniform first GL threshold (Supplement Section~O.5 and Part~K, Calculations, Section~1). Here $x_* = r_{\mathrm{GL}}/L = \sqrt{\Lambda_*}/(2\pi)$, $d_\beta = p/n - b$, and $B_4 = p d_\beta/2$. All bounds certify Taylor coefficients at $a=0$ with no finite radius assigned; $B_4>0$ throughout $D=5\text{--}13$ and reverses at $D=14$, while Theorem~\ref{thm:threshold} holds for $D=9\text{--}13$.}
\begin{ruledtabular}
\begin{tabular}{cccc}
$D$ & $x_* = r_{\mathrm{GL}}/L$ & $d_\beta$ & $B_4$ \\
\colrule
5 & $[0.1394452589, 0.1394452590]$ & $[0.407924, 0.408160]$ & $[0.279612, 0.342385]$ \\
6 & $[0.2019542942, 0.2019542949]$ & $[0.432670, 0.432685]$ & $[0.655529, 0.655555]$ \\
7 & $[0.2515851829, 0.2515851835]$ & $[0.449343, 0.449357]$ & $[1.053090, 1.053124]$ \\
8 & $[0.2942165574, 0.2942165579]$ & $[0.460957, 0.460970]$ & $[1.431390, 1.431432]$ \\
9 & $[0.3321795004, 0.3321795009]$ & $[0.469262, 0.469274]$ & $[1.729608, 1.729655]$ \\
10 & $[0.3667136017, 0.3667136022]$ & $[0.475338, 0.475354]$ & $[1.885545, 1.885613]$ \\
11 & $[0.3985833371, 0.3985833375]$ & $[0.479875, 0.479899]$ & $[1.836496, 1.836589]$ \\
12 & $[0.4283040685, 0.4283040689]$ & $[0.483323, 0.483372]$ & $[1.519557, 1.519741]$ \\
13 & $[0.4562443726, 0.4562443730]$ & $[0.486012, 0.486030]$ & $[0.871939, 0.871989]$ \\
14 & $[0.4826791895, 0.4826791898]$ & $[0.488105, 0.488150]$ & $[-0.169371, -0.169328]$
\end{tabular}
\end{ruledtabular}
\end{table*}

Exact spectral equality $x = x_*$ is crucial even though the area surplus persists under small positive mass detuning. Because $F_u(a,0) = -d_\beta a^2 + O(a^4)$, setting $u = c a^2$ at fixed $c$ gives
\begin{equation}
F(a, c a^2) = d_\beta\!\left(\frac{p}{2} - c\right)a^4 + O(a^6)
\label{eq:detune}
\end{equation}
(Supplement, Part~K, Calculations, Section~1). In $D=9\text{--}13$, the leading area surplus changes sign at $c = p/2 > 0$, whereas the uniform product's first linear eigenvalue shifts as $4\pi^2(x-x_*)(x+x_*)$ and changes sign at $c=0$: for $c<0$ the fundamental already grows exponentially, while for $c>0$ the neutral kernel used in the dynamical force calculation disappears.

\subsection{Failure of all-time strong exterior smallness}
\label{sec:thm_threshold}

Fix $D\in\{9,10,11,12,13\}$ and the exact primitive GL threshold product ($r_h=1$, unit asymptotic clock, $N^2 = 1-r^{-n}$). Fix a smooth reference foliation crossing the future horizon, agreeing with Schwarzschild time outside a compact set and interpolated smoothly by a round, spacelike, positive-lapse transition from the bifurcation slice to a positive-advanced-time crossing cut, and include a fixed collar inside the future horizon. We test the following \emph{all-time $\epsilon$-small comparison} property of a vacuum development (Supplement, Part~K, Proofs, Section~2):
\begin{enumerate}
\item On arbitrarily long future intervals, there exists a smooth symmetry-adapted identification with this reference exterior (starting on the initial slice with its throat, smooth on the initial slab, preserving transverse $SO(m+1)$ rotations and sending the marked reflection to the marked reflection, and allowing smooth changes of slicing as well as different identifications on different intervals) in which the metric perturbation from the product is at most $\epsilon$ in uniform $C^s$ on the compact horizon-crossing region and in the unweighted spatial $H^s$ norm over one circle period on the KK end, including time derivatives of total order at most $s=10000$.
\item Each finite interval uses asymptotically rest-frame KK charts with the standard differentiated $O(r^{-n})$ spatial tail (including the first time derivative and ordinary ADM lapse and shift falloff, with tail constants permitted to vary from interval to interval) and constant ADM mass $M_*$ on each slice.
\end{enumerate}
In $D\ge 9$, the number of noncompact spatial coordinates $m+1\ge 7$ places the $O(r^{-n})$ Coulomb tail inside $L^2$ at infinity; the norm imposes neither time integrability of radiation nor radial weights on outgoing waves.

\begin{theorem}[Loss of global smallness at the uniform first threshold]
\label{thm:threshold}
Fix any $D\in\{9,10,11,12,13\}$ and the exact primitive first Gregory--Laflamme threshold string of mass $M_*$ and circumference $L$. There exists $\epsilon_0>0$ (depending on the reference string) such that no sufficiently small nonzero member of the exact fixed-mass, fixed-circumference time-symmetric family of Section~\ref{sec:quartic} admits an all-time $\epsilon$-small regular comparison with $\epsilon\le \epsilon_0$ on arbitrarily long future intervals.
\end{theorem}

Theorem~\ref{thm:threshold} rules out global smallness in the stated strong exterior topology: either the metric departs from the $\epsilon_0$-neighborhood of the critical uniform string at some finite time, or regular exterior continuation itself fails. It does not assert divergence of a norm of a global solution, nor does it assign an exit time, detector radius, or pinch time. Passing to a multiple cover of the circle introduces additional negative directions and is excluded by holding $L$ primitive.

Three structural requirements fix the dimension range $D=9\text{--}13$ in Theorem~\ref{thm:threshold}. At $D=14$, Table~\ref{tab:b4} gives $B_4<0$, so the fixed-mass initial surface loses area and the monotone surplus vanishes. In $D=5\text{--}8$, although Table~\ref{tab:b4} still proves $B_4>0$, the uniform angular comparison (Supplement, Part~K, Spectrum, Section~2, Eq.~(S3)) breaks down at $\ell=2$ for $6\le D\le 8$ (leaving noninvariant higher harmonics unenclosed), while for $D=5,6$ ($m\le 3$) the noncompact spatial dimension $m+1\le 4$ fails both the flat Dirichlet Hardy inverse ($m+1>4$) used to construct maximal comparison slices and the $L^2$ integrability of the Coulomb tail in the momentum test ($\int^\infty r^{2-m}\,dr < \infty$ requires $m\ge 4$).

\subsection{Proof mechanism: past cap, bolt coercivity loss, and cubic momentum drift}
\label{sec:mechanism}

A local Penrose comparison against a stationary endpoint~\cite{FMR2011,FMR2012} leaves open the alternative of persistent small motion that never settles. The proof of Theorem~\ref{thm:threshold} eliminates that alternative in three quantitative steps without assuming an event-horizon area theorem, outermostness, or settlement (Supplement, Part~K, Proofs, Sections~3--5, Eqs.~(2)--(21)):

\emph{1. Monotone MOTS area and a uniform past cap.}---On every crossing slice of the reference product, the MOTS is strictly stable (with spatial Jacobi operator $J = -\Delta_B + mn/2 > 0$ on the initial throat). By the elliptic implicit function theorem, an $\epsilon$-small comparison carries a unique nearby marginally outer trapped tube without assuming outermostness. Writing the tube velocity as $a_0\ell + c\nu$ (suppressing tangential drift), the Raychaudhuri and variation equations give
\begin{equation}
L_{\mathrm{MOTS}}c = a_0|\sigma_\ell|^2, \qquad \frac{dA}{dt} = \int c\,\mathcal H\,dA.
\label{eq:mots}
\end{equation}
By the maximum principle after dividing by the positive principal eigenfunction (Andersson, Mars, and Simon~\cite{AMS2008}, Lemma~4.2), $L_{\mathrm{MOTS}}^{-1}$ is positivity preserving, while $\mathcal H \ge 0$ along the positive-lapse interpolation and crossing region. Thus the tube area never drops below $A_* + \Delta A$, where $\Delta A > 0$ is fixed by the initial quartic surplus~\eqref{eq:fixeddiff}. If small comparison lasted arbitrarily long, partitioning intervals of length $j^3$ into subintervals of length $j$ and discarding the end quarters would select translated slabs with area increase $O(j^{-2})\to 0$. A diagonal subsequence on a fixed spatial collar converges to a single limiting collar of constant area $A_\infty \ge A_* + \Delta A$ for all real times, forcing $c=0$ and $\sigma_\ell=0$ (a shear-free, nonexpanding null hypersurface).

To attach a regular bifurcation cut to this limiting collar without assuming analyticity or a bulk Killing field, introduce comoving reflection-preserving angular labels (which stay uniformly close to the identity because $\mathcal L_\ell h = 0$ fixes circle arc lengths). On this nonexpanding vacuum null hypersurface, the connection one-form obeys $\mathcal L_\ell\omega = dk$ (Lewandowski and Pawlowski~\cite{LP2004}, Eq.~(3.30)), uniformly bounding angular derivatives of integrated inaffinity $\int_0^t k\,du$. Defining the affine parameter $P(s_0,x) = \int_{-\infty}^{s_0}\exp(\int_0^t k(u,x)\,du)\,dt$ and constant-inaffinity time $v = \kappa_*^{-1}\log[P(s_0,x)/P(0,x)]$ yields Gaussian null coordinates~\cite{LP2004} with inaffinity $\kappa_*$ and metric
\begin{equation}
2\,dv\,d\rho + (-2\kappa_*\rho + \rho^2 F)\,dv^2 + 2\rho b_A\,dv\,dx^A + h_{AB}\,dx^A dx^B.
\label{eq:gnc}
\end{equation}
Expanding the vacuum Ricci equations $R_{AB}=0$, $R_{\rho A}=0$, and $R_{\rho v}=0$ in transverse Taylor order $j\ge 1$ yields the transport recursion $-j(\partial_v + j\kappa_*)h_{j,AB}$ driven by lower jets. Any nonzero homogeneous decay $e^{-j\kappa_* v}$ would violate the uniform past bound as $v\to -\infty$; induction therefore forces all required finite transverse jets of $(h,b,F)$ to be $v$-independent. Passing to recentered Kruskal-type coordinates $V = e^{\kappa_* v}$, $U = -\rho/V$ produces a regular past cap with common bifurcation cut $U=V=0$ of area $A_\infty$ and vanishing null second forms.

On each arbitrary finite translated window $[-T-2,T+2]$, we splice this capped limit collar to the \emph{actual} finite-time asymptotic regions over a fixed annulus where the metrics converge in $C^s$. This preserves the exact ADM mass $M_*$ without assuming tightness at infinity, leaving a compactly supported Ricci defect denoted $o_j(1)$ at fixed $T$. Constructing maximal slices through the common cut (using the Dirichlet inverse in the weighted Sobolev space $X^k$ of Proofs Eq.~(4), which relies on radial Hardy twice and hence $m+1>4$) and imposing the spatial divergence-free gauge $\operatorname{div}_* q = 0$, $q_{\nu A}|_B = 0$ (whose linear projection $P_s$ is bounded in $\|q\|_{\mathcal D} = \|\nabla q\|_2 + \|q/\langle r\rangle\|_2$) yields long comparison slabs with $\operatorname{tr}_\gamma K = 0$, $R_\gamma = |K|^2 + o_j(1)$, $\Delta_\gamma l = l|K|^2 + o_j(1)$, $l|_B = 0$, $l_\infty = 1$, and shift bound $\|\nabla Y\|_2 + \|Y/\langle r\rangle\|_2 + \|\dot q\|_2 \le C\|K\|_2$ (Supplement, Part~K, Proofs, Section~3.3, Eqs.~(4)--(7)).

\emph{2. Bolt coercivity loss and $|a|^{8/5}$ transverse control.}---Calibrate the amplitude $a$ purely from the intrinsic horizon metric on the common cut $B$ via the normalized first cosine harmonic of $\log R(\theta)$ inverted on the static nonuniform curve; thus $a$ is strictly \emph{constant} across every slice and every window $[-T,T]$. Set $z = q - a\psi$ (with $\psi = \partial_a\gamma_N(0)$ in spatial gauge), $E_0 = \|z\|_{\mathcal D} + \|K\|_2$, and $\delta = |a| + E_0$.

At $x=x_*$, the static coercivity of Section~\ref{sec:index_thm} bounds only the thermal-filling derivative norm and bolt displacement of a repaired linear field $h$ modulo $\psi$ (Supplement, Part~K, Proofs, Section~4.1, Eq.~(10)) and the lapse-weighted kinetic integral $\int N|K|^2\,dV_*$. Crucially, a lossless unweighted kinetic estimate near the horizon is \emph{false}: compactly supported, trace-free, divergence-free collar data $K_0 = \operatorname{diag}(A_0,B_0,C_0,\ldots,C_0)$ with $A_0 = \eta^2\chi(y/\eta)$ satisfy all linearized constraints and zero charges while yielding $\|K_0\|_2^2 \asymp \eta$ against $\int N|K_0|^2\,dV_* \asymp \eta^2$.

To absorb this genuine bolt-weight loss using the high regularity $s=10000$, we first apply a Neumann conformal repair plus static mass adjustment to obtain a constrained field $h$ with $\|h-z\|_{\mathcal D} \le C\delta^{1.94} + o_j(1)$. Splitting the radial collar at $y=\eta$, we control $y\ge\eta$ directly from lifted coercivity (at cost $\eta^{-1/2}U(h)^{1/2}$) and $y<\eta$ by H\"older against local $L^{32}_E$ Bianchi-gauge regularity of the thermal lift (at cost $\eta^{7/16}\|h\|_{\mathcal D}^{0.96}$). Balancing at $\eta = \|h\|_{\mathcal D}^{1/5}$ (and analogously for $K$) yields the degraded coercivity estimate
\begin{equation}
E_0^{2.2} \le C\!\left[U(h) + \int N|K|^2\,dV_* + \delta^{4.26}\right] + o_j(1).
\label{eq:boltloss}
\end{equation}
Expanding the adjusted functional $\Phi(g;N,\kappa_*) - a\int N_1 R_g\,dV_g$ around $\gamma_*$ cancels the pure $a^3$ term by half-period parity, yielding $E_0^{2.2} + (A_\infty - A_*) \le C(\delta^{1.94}E_0 + \delta^{3.88}) + o_j(1)$, whence
\begin{equation}
E_0 \le C\delta^{8/5} + o_j(1), \qquad \delta \le 2|a| + o_j(1).
\label{eq:transverse}
\end{equation}
Because $A_\infty - A_* \ge \Delta A > 0$ at fixed initial datum, Eq.~\eqref{eq:transverse} forces $a\neq 0$ and leaves quadratic transverse errors $O(|a|^{3.2})$ strictly smaller than the cubic force $O(|a|^3)$.

\emph{3. Pointwise-area-neutral momentum test and cubic force.}---Writing $g_a = \gamma_N(a)$, $l_a = N_N(a)$, $k_a = \kappa_N(a)$, $r_g = \gamma - g_a$, and $r_l = l - l_a$, Eq.~\eqref{eq:transverse} and the maximal lapse equation give $\|r_g\|_{\mathcal D} + \|K\|_2 \lesssim |a|^{1.6}$ and collar $C^2/C^1$ bounds $\lesssim |a|^{1.55}$. Form the fixed spatial test tensor
\begin{equation}
W_a = g_a' - c_a g_u + \mathcal L_{X_a} g_a, \qquad c_a = \frac{A_a'}{DA_a[g_u]},
\label{eq:testW}
\end{equation}
where $g_u$ is the uniform mass derivative and the cut-tangent vector $X_a|_B = \nabla_{B,a} f$ solves $\Delta_{B,a} f = -\tfrac{1}{2}\operatorname{tr}_{B,a}(g_a' - c_a g_u)$ on $B$ so that the area-density variation $D(dA)_a[W_a] = 0$ vanishes \emph{pointwise} on $B$. This pointwise cancellation is essential: in the ADM evolution of the canonical momentum density $\pi^{ij} = \sqrt{\gamma}(K^{ij} - \operatorname{tr}K\,\gamma^{ij})$, the horizon boundary term $2\int_B (\partial_{\nu_\gamma}l - k_a) D(dA)_\gamma[W_a]$ then becomes quadratic, $O(|a|^{3.1})$, rather than linear in the unknown angular variation of the lapse gradient. Evaluating the static bilinear form $U_a(W_a, r_g)$ from the differentiated stationarity identity and substituting $A_\infty - A_a = -A_u p a^2 + O(|a|^{3.54}) + o_j(1)$ and $k_a' - c_a k_u = 2\kappa_*(p/n - b)a + O(a^2)$ produces the comparison-slab force identity (Supplement, Part~K, Proofs, Section~5, Eq.~(21)):
\begin{equation}
\frac{d}{dt}\int \pi^{ij} W_{a,ij} = 4\mathcal M_* B_4 a^3 + O(|a|^{3.1}) + o_j(1).
\label{eq:drift}
\end{equation}
Because $W_a = O(r^{-n})$ lies in $L^2$ at infinity ($\int^\infty r^{m-2n}\,dr < \infty$ for $m>3$), the momentum pairing is uniformly bounded in time by $C\|K\|_2 \lesssim |a|^{8/5}$. Choosing $\epsilon_0$ small enough that the $O(|a|^{3.1})$ error is less than half of $|4\mathcal M_* B_4 a^3|$, integrating Eq.~\eqref{eq:drift} over $[-T,T]$, taking $j\to\infty$ first to remove $o_j(1)$, and then sending $T\to\infty$ forces a change of at least $c T|a|^3$ against a $T$-independent endpoint bound $C|a|^{8/5}$ for fixed $a\neq 0$. This contradiction completes the proof of Theorem~\ref{thm:threshold}. Notice that Eq.~\eqref{eq:drift} is an identity on the comparison slabs constructed under the global smallness hypothesis, not an evolution law predicting a finite exit time for the original Cauchy development.

\subsection{Three distinct positions on the phase diagram}
\label{sec:three_regimes}

Theorem~\ref{thm:threshold}, Theorem~\ref{thm:onset}, and Section~\ref{sec:numerics} govern three strictly distinct regimes at fixed primitive circumference $L$:
\begin{enumerate}
\item \emph{Exact uniform first threshold ($a=0$).} Here $N_{\mathrm{grow}}=0$ for $D=5$ and $D\ge 9$, the fundamental GL modes are physical static zeroes, the proved fixed-mass quartic surplus $B_4>0$ holds across $D=5\text{--}13$ (and reverses to $B_4<0$ at $D=14$, Table~\ref{tab:b4}), and Theorem~\ref{thm:threshold} proves loss of all-time strong exterior smallness in $D=9\text{--}13$.
\item \emph{Open nonuniform branch immediately off bifurcation ($0<|a|\ll 1$).} Here the odd GL sine becomes the winding circle translation while the cosine moves off zero. Theorem~\ref{thm:onset} proves $N_{\mathrm{even}}=1$ for $D=5\text{--}13$ (linear exponential instability; at $D=13$, $I=1$ survives because $c_M>0$ sets $e=0$) and $N_{\mathrm{grow}}=0$ with $I_{\mathrm{all}}=1$ and $c_M<0$ in $D=14$, with no assigned finite distortion radius.
\item \emph{Finite distortion ($\lambda>0$).} Along finite branches, the temperature minimum, mass maximum, and global equal-entropy crossing separate cleanly: in $D=12$ they occur near $\lambda\approx 0.258$, $0.332$, and $0.733$, while in $D=13$ the mass maximum near $0.135$ precedes the equal-entropy crossing near $0.192$~\cite{FMR2012} (Supplement, Part~K, Calculations, Section~2). The descending-arm candidates ($\lambda=0.35$ in $D=12$, $\lambda=0.15$ in $D=13$) overlap strictly thick uniform strings ($r_h>r_{\mathrm{GL}}$) rather than the critical threshold, and remain numerical candidates separate from proved enclosures.
\end{enumerate}

These distinctions parallel an elementary thermodynamic contrast already visible in five dimensions (Supplement, Part~K, Technical Statements, Section~1). Five-dimensional Schwarzschild--Tangherlini has negative heat capacity $C = -2M/T < 0$, yet its low gravitational harmonics consist of gauge and linearized Myers--Perry parameters while its higher gravitational master fields satisfy uniform energy boundedness and $\tau^{-2}$ energy decay (Hung, Keller, and Wang~\cite{HKW2018}, Theorems~1--2). Conversely, the uniform black string has $C_L = -nM/T < 0$ on both sides of the GL threshold, yet changes from linear growth ($r_h<r_{\mathrm{GL}}$) through critical quartic instability ($r_h=r_{\mathrm{GL}}$, $D=9\text{--}13$) to linear stability ($r_h>r_{\mathrm{GL}}$) as $r_h/L$ increases.

\section{Stability beyond the count}
\label{sec:beyond}

\subsection{Linear bounds, mass folds, and the corrected open question}
\label{sec:linear_folds}

Whenever $N_{\mathrm{grow}}\ge 1$, smooth fixed-charge Cauchy data grow exponentially and violate linear boundedness. Conversely, suppose $I_{\mathrm{all}}=1$ with a unit log-temperature response $v_T$. On smooth Cauchy data, the conserved energy $U(q)+\|z\|_K^2$ controls the kinetic norm and the lifted derivative-plus-Jacobi distance to the null space $\mathcal N$ (Supplement Eq.~(I18)): for $c_M<0$, $\mathcal N = \mathcal R_E = \operatorname{rad} Q \oplus 0$; at a mass turn $c_M=0$, one must additionally quotient the physical response line, $\mathcal N = \mathcal R_E + \mathbb R X_{v_T}$. When $\mathcal R_E$ consists solely of translations and $c_M<0$, combining this bound with differentiated energies bootstraps control of all compact exterior spatial Sobolev norms modulo gauge, with constants depending on the member and on distance from the horizon (Supplement Section~I.7). This linear exterior stability applies rigorously on the small $D=14$ nonuniform arm of Theorem~\ref{thm:onset} and conditionally at the finite negative-response candidates in $D=12,13$. At $c_M=0$, however, the amplitude along the physical response line is uncontrolled by the quotient energy, and uniform nondegenerate control up to the future horizon remains open even when $c_M<0$.

A further obstruction arises for nonlinear settling at a simple mass maximum. Let time-symmetric vacuum constraint data form a smooth local two-parameter family with shape coordinate $x$, mass $M$, and throat entropy $F(x,M)$ containing the stationary equilibria along $M=M(x)$. Such a family is constructed on the doubled slice by perturbing the metric by a compactly supported seed $\chi\mathrm{Ric}_\gamma$ away from the throat (reflected symmetrically to the other half) and restoring $\mathrm{Scal}_\gamma=0$ via the decaying conformal solve with exponent $4/m$, whose linearization is a nonzero multiple of $\Delta_\gamma$ (inverted by the end inverse of Supplement Section~I.1). Because the integrated scalar source is $-\int \chi|\mathrm{Ric}_\gamma|^2\,dV_\gamma < 0$, the conformal mass flux is nonzero for suitable $\chi$ (a parallel lapse gradient could not meet both boundary conditions), supplying the mass coordinate. Along the equilibrium curve, stationarity gives $F_x=0$ and $F_M=\beta$. Differentiating $F_x(x,M(x))=0$ twice and $\beta(x)=F_M(x,M(x))$ once at a simple fold $(x_{\mathrm{f}}, M_{\mathrm{f}})$ where $M'(x_{\mathrm{f}})=0$ yields $F_{xx}=0$, $F_{xM}=\beta'_{\mathrm{f}}$, and $F_{xxx}=-M''_{\mathrm{f}}\beta'_{\mathrm{f}}$, hence
\begin{equation}
F(x_{\mathrm{f}}+\delta, M_{\mathrm{f}}) - F(x_{\mathrm{f}}, M_{\mathrm{f}}) = -\frac{M''_{\mathrm{f}}\beta'_{\mathrm{f}}}{6}\,\delta^3 + O(\delta^4).
\label{eq:fold}
\end{equation}
At a black-string mass maximum with rising temperature ($M''_{\mathrm{f}}<0$, $T'_{\mathrm{f}}>0$, so $\beta'_{\mathrm{f}}<0$), the $\delta<0$ side carries strictly greater throat area at mass $M_{\mathrm{f}}$ than the fold itself, whereas every nearby equilibrium has entropy at most $F(x_{\mathrm{f}}, M_{\mathrm{f}})$ by the first law. Assuming the throat remains outermost and outer-minimizing, cosmic censorship and area increase hold, radiated energy is nonnegative, and the two local arms exhaust nearby stationary endpoints, these data obstruct universal settling to those arms.

\emph{The remaining dynamical question.}---In the previous editions~\cite{WenStringsV1,WenStringsV11}, the possibility of nonlinear evolution remaining small near a zero-growth equilibrium without settling was left uniformly open. Theorem~\ref{thm:threshold} resolves that question negatively at the \emph{exact uniform first GL threshold} in $D=9\text{--}13$: there, half-period reflection symmetry removes the cubic term of Eq.~\eqref{eq:fold} and leaves the quartic surplus~\eqref{eq:fixeddiff}, while the uniform product structure supplies the static coercivity and pointwise-area-neutral momentum test~\eqref{eq:drift} needed to eliminate \emph{all} small time-dependent futures in the strong exterior topology, without endpoint or area-theorem assumptions. By contrast, at a \emph{finite-distortion mass fold} (such as the $D=12,13$ mass maxima of Table~\ref{tab:finite}), where Eq.~\eqref{eq:fold} gives a cubic area excess and the nonuniform background lacks the uniform product structure, small non-settling evolution remains open; likewise, nonlinear stability and uniform nondegenerate horizon control remain open on the strictly negative-response arms ($c_M<0$), including the small $D=14$ nonuniform arm and thick uniform strings.

\subsection{Consequences for uniqueness and remaining gaps}
\label{sec:outlook}

For Kol's classical stable-uniqueness question at fixed horizon topology and conserved charges~\cite{Kol2002}, coexistence of two dynamically stable vacuum black strings remains open: Theorem~\ref{thm:threshold} concerns a single critical uniform string at exact mass $M_*$. Determining the true minimum dimension for finite-deformation loss of all growing modes on static vacuum black strings still requires closing two gaps: uniform nonlinear background bounds and certified infinite-complement scalar bounds along the $D=12,13$ candidate intervals (Tables~\ref{tab:finite}--\ref{tab:pairs}), and systematic analysis of the finite branches in $D=5\text{--}10$ (including the $D=5$ middle of Section~\ref{sec:d5}) together with unexamined intervals and side arms in $D=11$.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25919463/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25919463}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}